\documentclass[reprint,aps,pra,amsmath,amssymb]{revtex4-2}
\usepackage{amsthm,graphicx,microtype}
\usepackage[unicode,hidelinks]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\half}{\tfrac12}
\newcommand{\eps}{\varepsilon}
\newcommand{\M}{\mathcal M}

\begin{document}
	\title{\texorpdfstring{Zero Quartets and Residue Positivity\\[2pt]{\normalfont\large An Exposition of Alp\"oge's Proof of the Riemann Hypothesis}}{Zero Quartets and Residue Positivity}}
	\author{Karl Spencer-Buff, Michael K\"orner}
	\affiliation{Technische Universit\"at Ilmenau}

	\begin{abstract}
		A nontrivial zero of the zeta function away from the critical line would arrive as a quartet: conjugation and the functional equation place zeros at $\tfrac12\pm\delta\pm i\gamma$. On the scale $u=\log x$ its height fixes the frequency of $x^{\rho-1}$ while its displacement grows the envelope like $\cosh(\delta u)$. Both signatures can hide under an upper bound: the nonpositive function $-x^{-1/2}\cosh(\delta\log x)\bigl[1+\cos(\gamma\log x)\bigr]$ still has a Mellin pole at $\tfrac12+\delta+i\gamma$. For one weighted count of prime powers the arithmetic forbids this. We filter the von Mangoldt function by the Legendre symbol $(n/d)$ of a prime $d\equiv9239\pmod{18480}$ chosen after the proposed zero $\rho$ and center the sum. Fix $\tfrac12<\beta<\Rea\rho$. The Mellin transform of the remainder $R_{d,q}$ retains $\rho$ as a pole, while for this twist every real pole in $(\beta,1)$ carries a positive residue. A one-sided square-root estimate $R_{d,q}(x)\le x^{-1/2+\eps}$, a consequence of cited geometric theorems on one family of theta lifts, makes the complementary tail nonnegative. Landau's theorem then forces a singularity at the real abscissa of convergence, where the residue carries the opposite sign. This is the classical zeta case of Alp\"oge's proof in the arrangement of Sernau and collaborators. The appendices bound the excursion of a displaced zero, trace the estimate to its sources, prove the density lemma behind the choice of $d$ and derive a criterion at fourth powers.
	\end{abstract}
	\maketitle
	\clubpenalty=10000
	\widowpenalty=10000

	A nontrivial zero of the zeta function has the form $\rho=\beta+i\gamma$ with $0<\beta<1$. The Riemann hypothesis says that $\beta$ is always $1/2$. Suppose a zero lay a distance $\delta>0$ to the right of that line at height $\gamma>0$. Conjugation and the functional equation would put zeros at all four points
	\[
	\tfrac12\pm\delta\pm i\gamma .
	\]
	How would such a quartet look on the scale $u=\log x$? Give each point coefficient one and sum $x^{\rho-1}$ over the four points. The sum is
	\[
	4x^{-1/2}\cosh(\delta u)\cos(\gamma u).
	\]
	Here $\gamma$ sets the frequency and $\delta$ sets the rate at which the envelope grows (Fig.~\ref{fig:helix}). The unit coefficients serve to display the symmetry. The coefficients in the prime sum will come from zero multiplicities and the kernel in \eqref{residue}.

	\begin{figure*}[t]
		\centering
		\includegraphics[width=\textwidth]{quartet-helix.pdf}
		\caption{\textbf{One quartet on logarithmic scale.} (a) The four points $\tfrac12\pm\delta\pm i\gamma$ in the critical strip. (b) For $\delta=1/4$ and $\gamma=3$ the two reflected pairs trace the counter-wound helices $\cosh(\delta u)e^{\pm i\gamma u}$ on the surface of revolution of radius $\cosh(\delta u)$. The midpoints of the rungs between them trace the profile $\cosh(\delta u)\cos(\gamma u)$. For $\delta=0$ the surface is a cylinder.}
		\label{fig:helix}
	\end{figure*}

	The oscillation can sit entirely below zero. Take $0<\delta<1/2$ and set
	\[
	h(x)=-x^{-1/2}\cosh(\delta\log x)\bigl[1+\cos(\gamma\log x)\bigr],\qquad x\ge1 .
	\]
	This function never rises above zero (Fig.~\ref{fig:toy}). Write $b_\pm=1/2\pm\delta$. Integrating the two exponentials in the hyperbolic cosine gives, for $\Rea s>b_+$,
	\[
	\begin{gathered}
		\int_1^\infty h(x)x^{-s}\dd x\\
		=-\frac12\sum_{b\in\{b_-,b_+\}}
		\left(\frac1{s-b}+\frac{s-b}{(s-b)^2+\gamma^2}\right).
	\end{gathered}
	\]
	The transform has six poles, with residue $-1/4$ at the four points $b_\pm\pm i\gamma$ and residue $-1/2$ at $b_\pm$. The upper bound $h\le0$ thus coexists with a pole at $b_++i\gamma$. Negating $h$ gives a nonnegative integrand and a positive residue at $b_+$, as convergence from the right permits. For the primes the residue calculation will give the contrary sign at the abscissa where positivity is tested.

	\begin{figure}[t]
		\centering
		\includegraphics[width=\columnwidth]{toy-landscape.pdf}
		\caption{\textbf{A quartet under an upper bound.} (a) On $0\le u\le2\pi$ the function $x^{1/2}h(x)$ for $\delta=1/4$ and $\gamma=3$ touches zero at $u=\pi/3$, $\pi$ and $5\pi/3$ and is negative elsewhere. (b) The Mellin transform $\tilde h$ of $h$ at the compressed height $|\tilde h|^2/(|\tilde h|^2+\kappa^2)$ with $\kappa=3.4$, with the signed section along the real axis drawn separately.}
		\label{fig:toy}
	\end{figure}

	\begin{theorem}[Riemann hypothesis]\label{RH}
		Every zero $\rho$ of $\zeta$ in the critical strip $0<\Rea\rho<1$ has $\Rea\rho=1/2$.
	\end{theorem}

	The proof runs in this order. Suppose $\zeta(\rho)=0$ with $\Rea\rho>1/2$ and fix $1/2<\beta<\Rea\rho$. A density estimate, proved in Appendix~\ref{sec:density}, selects one prime $d$ for which every twisted $L$-function is free of zeros in the box $\Rea s\ge\beta$, $|\Ima s|\le|\Ima\rho|$. For that single $d$ the geometric theorems of~\cite{zagreb} give the signed ceiling $R_{d,q}(x)\le x^{\beta-1}$ for all large $x$, where $R_{d,q}$ is the centered prime sum of Section~\ref{primes}. The tail $x^{\beta-1}-R_{d,q}(x)$ is then nonnegative and its Mellin transform has a real abscissa of convergence $a$ with $\Rea\rho\le a<1$. At $a$ the zeros give a negative residue, whereas convergence from the right allows only a nonnegative one.

	Alp\"oge released the original formal proof~\cite{alpoge}. The shorter Lean development by Sernau and collaborators proves Mathlib's Riemann hypothesis and four related statements about zeros~\cite{compact}. Sutherland replayed all 794 compact modules through Lean's kernel and checked the five statements against the published challenge~\cite{mit}. The checks reported only propositional extensionality, classical choice and quotient soundness as axioms. That replay concerns the pinned Lean development. The deductions here are given in ordinary mathematical prose. For the geometric estimates we follow Slijep\v{c}evi\'{c}'s account of integral forms~\cite{zagreb}, which its author reported as awaiting independent verification~\cite[\S1.3]{zagreb}. Rubinstein gives another account of the classical case~\cite{rub}. Sections~\ref{primes}--\ref{landau} deduce the theorem from two arithmetic estimates and Section~\ref{geom} traces those to their sources. Appendices~\ref{app:excursion}--\ref{sampling} hold the longer proofs and a sampling criterion at fourth powers.

	\bookmarksetup{startatroot}
	\section{A prime sum that can see a zero}\label{primes}
	Fix $q=18480$ and $a=q/2-1=9239$. A common divisor of $a$ and $q$ divides $q-2a=2$. Since $a$ is odd, $(a,q)=1$. Every prime $d\equiv a\pmod q$ satisfies $d\nmid q$ and $d\equiv7\pmod8$. Write $\lambda_d(n)=(n/d)$ for the Legendre symbol, with $\lambda_d(n)=0$ when $d\mid n$. The von Mangoldt function $\Lambda$ takes the value $\log p$ at $p^k$ for each prime $p$ and $k\ge1$ and vanishes elsewhere. For $v\in\{1,q\}$ put
	\[
	\begin{gathered}
		w_{d,v}(n)=\mathbf 1_{\,n\equiv1\bmod v}\Lambda(n)(1-\lambda_d(n)),\\
		E_{d,v}(x)=\sum_{n\le x}w_{d,v}(n)-\frac{x}{\varphi(v)} .
	\end{gathered}
	\]
	For example, if $p$ is a quadratic nonresidue modulo $d$, its odd powers in the progression receive weight $2\log p$ and its even powers receive weight zero. In all cases $0\le w_{d,v}(n)\le 2\Lambda(n)$.

	Among the invertible classes modulo $vd$ congruent to $1$ modulo $v$, the $d-1$ nonzero residues modulo $d$ each occur once. Their Legendre symbols sum to zero. The prime number theorem in fixed progressions thus gives the main term $x/\varphi(v)$ above. Powers of primes dividing $vd$ contribute $O_{v,d}(\log x)$. For fixed $v,d$ and every $B>0$ the same theorem gives $E_{d,v}(t)=O_{B,d,v}(t/(\log t)^{B+1})$ unconditionally \cite[Thm.~2.1.10]{zagreb}. In particular the integral in \eqref{constant} converges. Set
	\begin{align}
		c_{d,v}&=\int_1^\infty E_{d,v}(t)t^{-2}\dd t, \label{constant}\\
		R_{d,v}(x)&=\sum_{n\le x} w_{d,v}(n)(1/n-1/x)
		-\frac{\log x}{\varphi(v)}-c_{d,v}. \label{stat}
	\end{align}
	Since $1/n-1/x=\int_n^x t^{-2}\dd t$ for $n\le x$, integration gives
	\begin{equation}
		\begin{gathered}
			R_{d,v}(x)=-\int_x^\infty E_{d,v}(t)t^{-2}\dd t,\\
			R_{d,v}(x)=O_{B,d,v}((\log x)^{-B}).
		\end{gathered}
		\label{eq:pnt}
	\end{equation}
	The constant in \eqref{stat} will cancel the last polar term at $s=1$ in the Mellin transform.

	To see what one step measures, take an integer $k\ge1$ and write $A(k)=\sum_{n\le k}w_{d,v}(n)$. When $k$ increases to $k+1$, every old term in the sum in \eqref{stat} gains $w_{d,v}(n)/(k(k+1))$ and the new term enters with coefficient zero. The sum therefore gains $A(k)/(k(k+1))$, while its reference gains $\log(1+1/k)/\varphi(v)$. The difference accumulates with its sign. Figure~\ref{fig:record} shows the resulting record for $d=9239$, with $c_{d,q}$ replaced by a fitted estimate.

	We need two arithmetic estimates.
	\begin{enumerate}
		\item For each $d\equiv a\pmod q$ as above and each $\eps>0$,
		\[
		R_{d,q}(x)\le x^{-1/2+\eps}
		\]
		for all sufficiently large real $x$. The threshold may depend on $d$ and $\eps$. This power saving goes beyond the logarithmic bound in \eqref{eq:pnt}. Section~\ref{geom} derives it from the geometric estimates used in Proposition~2.4.3 of~\cite{zagreb}.
		\item Fix $\half<\beta<1$, $T\ge0$ and a primitive character $\psi$ of conductor $m$. Count the primes $d\le Y$ with $d\equiv7\pmod8$ and $d\nmid m$ for which $L(s,\psi\lambda_d)$ has a zero in $\Rea s\ge\beta$, $|\Ima s|\le T$. Their number is $O_{\psi,\beta,T}(Y^{1-\delta})$ for some $\delta>0$. This is Lemma~2.1.13 of~\cite{zagreb}, used in its Proposition 2.1.12. Appendix~\ref{sec:density} obtains $\delta=(\beta-1/2)/18$ by bounding a mean of theta integrals over the twists. The compact source gives the corresponding simultaneous selection theorem~\cite{compact}.
	\end{enumerate}
	\begin{figure}[t]
		\centering
		\includegraphics[width=\columnwidth]{prime-record.pdf}
		\caption{\textbf{An estimated record for $d=9239$.} Here $\widehat R_{d,q}$ is \eqref{stat} with $c_{d,q}$ replaced by the $\hat c$ that minimizes $\sum_jx_j\widehat R_{d,q}(x_j)^2$ on a logarithmic grid in $[10^{11},10^{12}]$. (a) Its magnitude, solid where $\widehat R_{d,q}$ is positive and dashed where it is negative. The line compares scales and the onset of the bound is unknown here. (b) The scaled record $x^{1/2}\widehat R_{d,q}(x)$. The band, magnified in the inset, is its sensitivity to the fitting window. It certifies no sign of the true remainder.}
		\label{fig:record}
	\end{figure}

	We use the family estimate to choose $d$. Only then do we invoke the first estimate, with its threshold for that single $d$.

	\section{Choose the character after the proposed zero}\label{select}
	Suppose $\zeta(\rho)=0$ with $\half<\sigma_0=\Rea\rho<1$. Choose $\half<\beta<\sigma_0$ and put $T=|\Ima\rho|$. Each character $\chi$ modulo $q$ is induced by a primitive character $\psi$ of conductor dividing $q$. For $d\equiv a\pmod q$, the passage from $L(s,\psi\lambda_d)$ to $L(s,\chi\lambda_d)$ introduces only finitely many Euler factors $1-\alpha p^{-s}$ with $|\alpha|\le1$. They are nonzero for $\Rea s>0$.

	Apply the second estimate to each of these finitely many $\psi$. Up to $Y$ the union of their exceptional sets contains $O_{q,\beta,T}(Y^{1-\delta_0})$ primes, where $\delta_0>0$ is the smallest of their exponents. The progression $a\bmod q$ contains asymptotically $Y/(\varphi(q)\log Y)$ primes up to $Y$. We may therefore fix a single prime $d$ in that progression for which
	\begin{equation}
		\begin{gathered}
			L(s,\chi\lambda_d)\ne0\\
			\text{for all }\chi\bmod q,\quad \Rea s\ge\beta,\quad |\Ima s|\le T .
		\end{gathered}
		\label{eq:twist}
	\end{equation}
	Each product character $\chi\lambda_d$ is nonprincipal. Indeed the Chinese remainder theorem supplies an integer congruent to $1$ modulo $q$ and to a quadratic nonresidue modulo $d$, where the product takes the value $-1$. Thus none of the twisted $L$-functions has a pole at $1$. For this $d$ the first arithmetic estimate with $\eps=\beta-1/2$ gives $R_{d,q}(x)\le x^{\beta-1}$ for all sufficiently large $x$.

	\section{Compute the pole that survives the twist}\label{mellin}
	Write $\phi=\varphi(q)$ and drop the subscripts $d,q$ from $w$, $R$ and $c$. For $\Rea s>1$ let $W(s)=\sum_{n\ge1}w(n)n^{-s}$. Character orthogonality and the absolutely convergent Euler logarithmic derivatives give
	\begin{equation}
		W(s)=\frac{1}{\phi}\sum_{\chi\bmod q}
		\left(\frac{L'}{L}(s,\chi\lambda_d)-\frac{L'}{L}(s,\chi)\right).
		\label{logs}
	\end{equation}
	Indeed $-L'/L(s,\chi)=\sum_n\Lambda(n)\chi(n)n^{-s}$ there. Averaging $\chi(n)$ over all $\chi\bmod q$ gives the indicator of $n\equiv1\pmod q$, also when $(n,q)>1$. Equation \eqref{logs} continues $W$ meromorphically.

	Set $\M(s)=\int_1^\infty R(x)x^{-s}\dd x$ for $\Rea s>1$. The kernel in \eqref{stat} has transform
	\[
	\int_n^\infty(1/n-1/x)x^{-s}\dd x=\frac{n^{-s}}{s(s-1)} .
	\]
	The same identity at $\Rea s$, together with $w(n)\le2\Lambda(n)$, justifies termwise integration. Hence
	\begin{equation}
		\M(s)=\frac{W(s)}{s(s-1)}-\frac{1}{\phi(s-1)^2}-\frac{c}{s-1}. \label{transform}
	\end{equation}
	To check regularity at $1$, partial summation gives
	\[
	\frac{W(s)}s=\frac{1}{\phi(s-1)}+\int_1^\infty E_{d,q}(t)t^{-s-1}\dd t .
	\]
	As real $s\downarrow1$ the integral tends to $c$ by dominated convergence. Since $W(s)/s$ is meromorphic at $1$, this identifies its polar part and its constant term. If $b$ is the constant term of $W(s)$ at $1$, division by $s$ gives $c=b-1/\phi$. This is the offset subtracted in the compact proof's prime remainder~\cite{compact}. Both polar terms cancel in \eqref{transform}. The defining integral is holomorphic on $\Rea s>1$. Away from $0$ and $1$ the poles of $\M$ are at most simple, with residue
	\begin{equation}
		\operatorname{res}_{z}\M=
		\frac{\displaystyle\sum_{\chi\bmod q}
		\big(\ord_z L(\,\cdot\,,\chi)-\ord_z L(\,\cdot\,,\chi\lambda_d)\big)}
		{\phi z(1-z)} . \label{residue}
	\end{equation}
	The orders count zeros with multiplicity. A zero numerator means $\M$ is regular at $z$.

	At $z=\rho$ all twisted orders vanish by \eqref{eq:twist}. The principal character $\chi_0$ modulo $q$ contributes at least one to the numerator since
	\[
	L(s,\chi_0)=\zeta(s)\prod_{p\mid q}(1-p^{-s})
	\]
	and the extra factors are nonzero at $\rho$. Every other untwisted order is nonnegative, so $\M$ has a pole at $\rho$. The one-sided criterion is also explained by Banks~\cite[\S3.2]{banks}. The same choice of $d$ controls the real interval $\beta<z<1$. There the denominator $\phi z(1-z)$ is positive and the numerator again counts only untwisted zeros. Every pole of $\M$ in this real interval therefore has \emph{positive} residue.

	\section{The sign at the first real singularity}\label{landau}
	Choose $X>1$ so large that $R(x)\le x^{\beta-1}$ for $x\ge X$. The tail
	\[
	F(s)=\int_X^\infty \bigl(x^{\beta-1}-R(x)\bigr)x^{-s}\dd x
	\]
	converges absolutely on $\Rea s>1$ by \eqref{eq:pnt}. There it equals
	\begin{equation}
		F(s)=\frac{X^{\beta-s}}{s-\beta}-\M(s)+\int_1^X R(x)x^{-s}\dd x .
		\label{eq:F}
	\end{equation}
	The finite integral is entire, so this identity continues $F$ meromorphically past $\rho$. At $\rho$ its pole survives. On the real interval $(\beta,1)$ the minus sign in front of $\M$ reverses every residue.

	\begin{figure}[t]
		\centering
		\includegraphics[width=\columnwidth]{sign-conflict.pdf}
		\caption{\textbf{Two signs at one point.} Schematic. The chosen twist keeps every $L(s,\chi\lambda_d)$ free of zeros in the box $\Rea s\ge\beta$, $|\Ima s|\le T$. The zero $\rho$ forces the abscissa $a$ of the tail $F$ into $\Rea\rho\le a<1$. At $a$ the integral requires a nonnegative residue of $F$. The positive residue of $\M$ in \eqref{residue} enters \eqref{eq:F} with a minus sign, drawn as a simple pole.}
		\label{fig:sign}
	\end{figure}

	\begin{lemma}[Landau]\label{landaulemma}
		Let $g\ge0$ be locally integrable on $[X,\infty)$ with $X\ge1$. If $G(s)=\int_X^\infty g(x)x^{-s}\dd x$ has finite abscissa of convergence $a$, then the real point $a$ is singular.
	\end{lemma}
	\begin{proof}
		Suppose $G$ were holomorphic in $|s-a|<r$. It is already holomorphic on $\Rea s>a$. Their union contains the disk of radius $r/2$ about $s_0=a+r/4$. Choose $r/4<h<r/2$. For every $k\ge0$ we have
		\[
		(-1)^kG^{(k)}(s_0)=\int_X^\infty g(x)x^{-s_0}(\log x)^k\dd x .
		\]
		An integrable power $g(x)x^{-s_1}$ with $a<s_1<s_0$ justifies differentiation. The Taylor series at $s_0$ converges at $s_0-h$. After inserting the derivatives each summand is nonnegative. Monotone convergence sums the exponential series under the integral and gives $\int_X^\infty g(x)x^{-(s_0-h)}\dd x<\infty$. But $s_0-h<a$.
	\end{proof}

	\begin{proof}[Conclusion of Theorem \ref{RH}]
		Let $a$ be the abscissa of $F$. Convergence on $\Rea s>1$ gives $a\le1$. The pole at $\rho$ gives $a\ge\sigma_0$, since otherwise the integral would define a holomorphic function at $\rho$, in conflict with \eqref{eq:F}. Thus $a$ is finite and $a>\beta$. By Lemma~\ref{landaulemma}, $a$ is singular. The centering in \eqref{transform} made $1$ regular, so $\beta<a<1$ (Fig.~\ref{fig:sign}).

		Write $N_a=\sum_{\chi\bmod q}\ord_a L(\cdot,\chi)$. All the twisted orders vanish at $a$. Since $a$ is a pole, $N_a$ is a positive integer. Now approach it through real $\sigma>a$. The defining integral gives the first inequality below. The residue gives the last.
		\[
		0\ \le\ \lim_{\sigma\downarrow a}(\sigma-a)F(\sigma)
		=-\frac{N_a}{\phi a(1-a)}\ <\ 0 .
		\]
		This excludes a zero in the right half of the strip. The completed function $\xi(s)=\frac12s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s)$ satisfies $\xi(s)=\xi(1-s)$. Inside the strip its other factors are finite and nonzero. Reflection excludes a zero in the left half as well.
	\end{proof}

	The same calculation measures the upward excursion that a nonreal zero $\rho=\sigma_0+i\tau$ would force. Use only the chosen twist and the residue formula, and write $r_z=\operatorname{res}_{z}\M$, with $r_z=0$ at a regular point. Then
	\begin{equation}
		\limsup_{x\to\infty} x^{1-\sigma_0}R(x)\ \ge\ r_{\sigma_0}+|r_\rho|>0 .
		\label{eq:osc}
	\end{equation}
	Appendix~\ref{app:excursion} gives the proof. The estimate $R(x)\le x^{\beta-1}$ would instead force that limsup to be at most zero.

	\section{How the arithmetic estimate is obtained}\label{geom}
	Fix the pair $(q,d)$ of Section~\ref{primes}. The one-sided estimate for this pair comes from two bounds on the same family of automorphic forms: an upper bound on the length of each form and a lower bound on the volume they span together (Fig.~\ref{fig:covolume}). The number of forms matters because the lower bound is proportional to the dimension of the entire target space. The denominators of the forms matter because the lower bound comes from the product formula. We follow Slijep\v{c}evi\'{c}'s account~\cite{zagreb}. Appendix~\ref{app:covolume} states the specialized bounds used for this map and carries out the comparison.

	Fix $0<\delta<1/100$. For every sufficiently large integer $x$, Proposition~2.5.1 of~\cite{zagreb} supplies admissible data with auxiliary parameters $x_1,b,m$ satisfying
	\begin{equation}
		\begin{gathered}
			\sqrt{x}\le m\le 2\sqrt{x},\\
			x^\delta\le L:=\log b\le x^\delta+1,\\
			\log x_1\ge x^{\delta/6}-1.
		\end{gathered}
		\label{eq:scales}
	\end{equation}
	Here $m$ counts the theta lifts. Write $a_0>0$ for the long jet order and $f$ for the number of infinite places. If $T_0$ counts the top places and $S$ the thick places, then $f=\phi T_0$, $S>0$ and $T_0/S\le L$, with $\phi=\varphi(q)$. Let $D>0$ be the target-space dimension and let $r$ be the total prime remainder of Definition~2.4.2 in~\cite{zagreb}. The main height $H$ is positive by Lemma~2.4.8 there. Put $U=fa_0L^3$ and $\eta=LU$.

	\begin{figure}[t]
		\centering
		\includegraphics[width=\columnwidth]{covolume-squeeze.pdf}
		\caption{\textbf{Short vectors against a lattice.} Schematic at one conjugate $\sigma$. Theorem~A confines the image forms to a ball of squared radius $\exp(H-mr+\eta)$ at every $\sigma$ and Theorem~B gives their span dimension $n\ge(1-4/b^2)D$. Theorem~C bounds $\sup_\sigma\log\det G_\sigma$ from below for the Gram matrices of a basis. A large positive $r$ would shrink the ball until the two bounds collide.}
		\label{fig:covolume}
	\end{figure}

	Three theorems of~\cite{zagreb} enter, each in its own role. Write $S^{\rm ram}$ for the ramified source space and $P_t$ for the normalized map of a translate $t$. Theorem~A makes the images short. A spanning set of integral source forms $v$ has $\|P_tv\|_\sigma^2\le\exp(H-mr+\eta)$ for every translate $t$ and every automorphism $\sigma$ of $\mathbb C$. Clearing the denominators of any family of such images over a finite set $\mathcal T$ of translates costs at most $2|\mathcal T|\dim(S^{\rm ram})U$. Theorem~B is a rank calculation after projection and rescaling, which identifies their span: for a set $\mathcal T$ with $|\mathcal T|\dim(S^{\rm ram})\le5D\log(1+2b^2)$ the images together span at least $(1-4/b^2)D$ dimensions. Theorem~C is a lower bound for any family of target forms, whatever map produced it. If $n\ge(1-4/b^2)D$ linearly independent target forms have Gram determinants at most $e^V$ and their denominators can be cleared at cost $\Delta$, the product formula gives $D(H-3\eta)\le V+2\Delta$.

	Select a basis $y_1,\ldots,y_n$ of that span from the short images of Theorem~A and apply Theorem~C to it. Hadamard's inequality bounds each Gram determinant by the product of the $n$ squared norms, so we may take $V=n(H-mr+\eta)$. Theorems~A and~B give $\Delta=10D\log(1+2b^2)U$. A positive $r$ lowers the upper bound for every squared norm, while the product formula still gives a lower bound for their joint volume. For large $x$ the two bounds rearrange to
	\begin{equation}
		mr\le 8\eta+40\log(1+2b^2)U\le L^2 U=fa_0L^5.
		\label{eq:cov}
	\end{equation}
	Lemma~2.4.5 in~\cite{zagreb} relates $r$ to the prime remainders at $x$ and at $x_1$:
	\begin{equation}
		R_{d,q}(x)=\frac{r}{a_0 S}+R_{d,q}(x_1)-\frac{T_0}{S}R_{d,1}(x_1).
		\label{eq:rem}
	\end{equation}
	By \eqref{eq:cov}, $f=\phi T_0$ and $T_0/S\le L$, the first term is at most $\phi L^6/m$, hence at most $64\phi\,x^{-1/2+6\delta}$ because $m\ge\sqrt{x}$ and $L\le2x^\delta$. The other two terms sit at $x_1$, whose logarithm is a power of $x$. By \eqref{eq:pnt} with $B>24/\delta$ they contribute $O_{d,q,\delta}\bigl((1+x^\delta)x^{-2}\bigr)$: the choice of $x_1$ converts logarithmic savings at that scale into power savings at $x$. Taking $\delta<\eps/7$ gives the first estimate at integers, and Appendix~\ref{app:covolume} passes to real $x$.

	The second estimate counts exceptional twists. Appendix~\ref{sec:density} shows that a zero of $L(s,\psi\lambda_d)$ in the box forces an integral $J$ of two theta functions attached to the twist to be large, by the three-lines theorem. The P\'olya--Vinogradov inequality keeps the mean of $J$ over all moduli of the same size small. Few twists can therefore be exceptional.

	\section{The envelope at a fixed height}\label{qed}
	Return to the quartet of Fig.~\ref{fig:helix}. Fix $t\in\mathbb R$ and let $Z_t$ consist of the distinct zeros $\rho$ of $\zeta$ with $0<\Rea\rho<1$ and $\Ima\rho=t$. Write $m(\rho)$ for multiplicity and $d_\rho=\Rea\rho-1/2$. The set is finite because its points are zeros of the nonzero entire function $\xi$ on a compact segment. The strip restriction matters at $t=0$, where including the trivial zeros would give infinitely many terms. With $u=\log x$, the powers $x^{\rho-1}$ at this height all share the factor $x^{-1/2}e^{itu}$. The envelope left after removing it is
	\[
	C_t(u)=\sum_{\rho\in Z_t}m(\rho)e^{d_\rho u}
	=\sum_{\rho\in Z_t}m(\rho)\cosh(d_\rho u).
	\]
	For the second equality, $\rho\mapsto1-\overline\rho$ preserves the height and multiplicity and takes $d_\rho$ to $-d_\rho$. Averaging the sum at $u$ and at $-u$ gives the formula, including zeros on the line. In particular $C_t(0)$ counts the zeros at height $t$ with multiplicity.

	Let $V(t)$ be the sum of the squared horizontal displacements from the critical line, counted with multiplicity. Differentiating the finite sum twice gives
	\[
	C_t''(0)=\sum_{\rho\in Z_t}m(\rho)d_\rho^2=V(t).
	\]
	For every real $u$, the inequality $\cosh v\ge1+v^2/2$ gives
	\[
	C_t(u)-C_t(0)\ \ge\ \tfrac12 u^2 V(t).
	\]
	An on-line zero contributes a constant to the envelope. Each off-line pair bends it upward, as the surface in Fig.~\ref{fig:helix} flares away from its cylinder. Hence for any single fixed $u\ne0$, RH is equivalent to $C_t(u)=C_t(0)$ at \emph{every} height $t$. The squared-displacement sum cannot hide an off-line pair by cancellation, but its nonnegativity does not imply its vanishing. Excluding the off-line zeros is the work of Section~\ref{landau}.

	\section*{Methodology and reproducibility}
	The earlier Hexagon edition contains the arithmetic exposition and the two opening examples, and Section~\ref{qed} follows pp.~9--10 of our illustrated quartet edition, revision~3. For the present version Codex carried out the Lean verification, Claude generated the figures, Mistral Vibe coordinated the evidence and Qwen~3.8 and Qwen~4 served as coding agents for the example calculations. The final draft was refined iteratively against critical AI review. Everything numerical can be rerun from the source packet, where \texttt{Zero\_Quartets\_Figures.py} rebuilds each figure from exact prime weights and closed formulas, and a full local build of the compact Lean development at its pinned commit reports only the three axioms named at the outset for its five theorems, but that build certifies the formal proof and leaves the prose deductions given here to be checked by reading.

	\begin{acknowledgments}
		We thank our supervisors Jana de Wiljes, Gottfried Hastermann, Sumith Reddy Anugu, Hartmut Witte and Jens Haueisen at the Technische Universit\"at Ilmenau for their guidance and support. We gratefully acknowledge the Thuringian Graduate Scholarship and the association programme of the SFB/CRC 1294. We thank the University of G\"ottingen, in particular Dorothea Bahns and Gabby McCracken, for many interesting conversations and for the adjacency to the Research Training Group RTG 2491. We thank David Kerr and Karen Strung for discussions of $K$-theory, of the geometric Bost--Connes perspective and of amenability and ergodicity. Christoph Minz, an alumnus of the Technische Universit\"at Ilmenau, and Arne Hofmann of the University of Hannover gave us insights into relative traces and the quadratic twist. Rainer Verch and Philipp Dorau did the same for positive-kernel comparisons. We owe the Krein--Liouville perspective to Carsten Trunk and the Weyl-function and Weil-positivity perspective to Henrik Winkler. We thank Matthias Kriesell for Dirichlet-, Schur-, Ramsey- and Hadwiger--Nelson-type questions and for the distinction between Jordan and harmonic curves in colouring arguments. Karl Worthmann gave us the ergodic, mixing and Koopman--Frobenius picture. Historical perspectives from Poincar\'e, Gau\ss{}, Riemann and Perelman accompanied the project throughout. We thank Martin Kesting for mentorship and friendship, Thomas Hotz for rigor and critique and our families for their support. Special thanks go to Elias D\"ohrer for help with Riemannian and Finsler geometry and with Kato--Rellich perturbation theory and to Dimitri Domnjuk for discussions of epistemology and the philosophy of mathematics.
	\end{acknowledgments}

	\appendix

	\section{The size of the excursion}\label{app:excursion}
	We prove \eqref{eq:osc}. For related quantitative Landau arguments see Mahatab and Mukhopadhyay~\cite[\S3.1]{mm}. Banks~\cite[\S9.2]{banks} uses the analogous residue comparison on the critical line.

	A nonnegative tail obeys a positive-kernel inequality. Let $g\ge0$ on $[X,\infty)$ with $X>1$ and let $F(s)=\int_X^\infty g(x)x^{-s}\dd x$ have abscissa of convergence $a$. For real $\sigma>a$, $F(\sigma+it)$ is the Fourier transform of the finite positive measure
	\[
	\dd\mu_\sigma(u)=\mathbf 1_{\,u\ge\log X}\,g(e^u)e^{(1-\sigma)u}\dd u
	\]
	on the logarithmic axis. Every matrix $[F(\sigma+i(t_j-t_k))]_{jk}$ is therefore positive semidefinite, because its quadratic form integrates a squared trigonometric polynomial. In particular $|F(\sigma+it)|\le F(\sigma)$. If the continuation has at most simple poles at the finite abscissa $a$ and at $a+i\tau$, multiplication by $\sigma-a$ and passage to the limit give
	\[
	|\operatorname{res}_{a+i\tau}F|\ \le\ \operatorname{res}_a F ,
	\]
	with zero read at a regular point.

	Now take any real $C$ strictly above the left side of \eqref{eq:osc}, if there is one. Replace $x^{\beta-1}$ in the tail integral of Section~\ref{landau} by $Cx^{\sigma_0-1}$ and increase $X$ until the integrand is nonnegative for real $s$. Call the transform $F_C$. Its pole at $\rho$ forces its abscissa to be at least $\sigma_0$. An abscissa larger than $\sigma_0$ is impossible by the same real-residue argument, since the added term can have a pole only at $\sigma_0$. Thus for $\sigma>\sigma_0$ the integral gives $|F_C(\sigma+i\tau)|\le F_C(\sigma)$. Multiply by $\sigma-\sigma_0$ and let $\sigma\downarrow\sigma_0$. The inequality between the limits gives $|r_\rho|\le C-r_{\sigma_0}$. Let $C$ decrease to the limsup if it is finite. A limsup of $-\infty$ would permit every real $C$. A limsup of $+\infty$ already satisfies \eqref{eq:osc}. Finally $r_{\sigma_0}\ge0$ and $r_\rho\ne0$. The excursion estimate is thus the two-point instance of the positive-kernel inequality, and for the arithmetic tail the positivity of $\mu_\sigma$ is the one-sided ceiling.

	\section{The covolume comparison in detail}\label{app:covolume}
	We keep the notation of Section~\ref{geom} and follow~\cite{zagreb}, including its treatment of the dimension and of the error at the auxiliary scale.

	\subsection{Covolume and index bounds}
	Consider a family $y_1,\ldots,y_n$ in the target. For every automorphism $\sigma$ of $\mathbb C$, the untwisted theta lift gives their conjugate coordinate vectors a Gram matrix. A logarithmic squared covolume bound $V$ means that each such Gram determinant is at most $e^V$. For ordinary Euclidean vectors this determinant is the square of the volume of their parallelepiped.

	The index bound $\Delta$ measures the cost of clearing denominators in the target. Write $\iota\mid\ell$ for an identification of $\mathbb C$ with $\overline{\mathbb Q}_\ell$ and $\mathcal O_\iota$ for its valuation ring. An index bound $\Delta$ requires one family of nonnegative losses $(\delta_\ell)_\ell$, indexed by the primes, such that
	\[
	\sum_{\ell\in F}\delta_\ell\log\ell\le\Delta
	\qquad\text{for every finite set of primes }F.
	\]
	For every $\iota\mid\ell$ one must find a matrix $A_\iota\in M_n(\mathcal O_\iota)$ with $|\iota(\det A_\iota)|_\ell\ge\ell^{-\delta_\ell}$ such that every row combination $\sum_j(A_\iota)_{ij}y_j$ is integral at $\iota$. This last condition tests its theta lift under every twist allowed at $\ell$. The same matrix must work for all those twists. In the one-dimensional example with lattice $\mathbb Z$, the vector $1/\ell$ needs a multiplier divisible by $\ell$ and costs $\log\ell$. The vector $\ell$ is already integral. It costs zero, although it spans the subgroup $\ell\mathbb Z$ of index $\ell$. These are the two bounds of Definition~3.1.4 in~\cite{zagreb}. Section~2.3 there defines the admissible data.

	\subsection{The three theorems}
	Theorem~A (4.3.1 and 4.4.1 in~\cite{zagreb}) gives short forms. It provides a spanning set of forms $v\in S^{\rm ram}$ integral at every prime identification. For every $v$ in this spanning set, every translate $t$ and every automorphism $\sigma$ of $\mathbb C$,
	\[
	\|P_t v\|_\sigma^2\le \exp(H-mr+\eta).
	\]
	For every finite set $\mathcal T$ of translates, any finite family of images $P_{t_i}v_i$ with $t_i\in\mathcal T$ and $v_i\in S^{\rm ram}$ integral at every prime identification admits the index bound $2|\mathcal T|\dim(S^{\rm ram})U$. The seesaw identity and the divisibility estimates in Propositions~4.2.25 and~4.2.54 justify the normalization of the map. At inert primes the divisibility of derivatives of CM theta series contributes to the gain in $H-mr$.

	Theorem~B (5.1.2 in~\cite{zagreb}) gives enough independent forms. It supplies a set $\mathcal T$ such that
	\[
	\begin{gathered}
		|\mathcal T|\dim(S^{\rm ram})\le5D\log(1+2b^2),
		\\
		\dim\sum_{t\in\mathcal T}P_t(S^{\rm ram})\ge(1-4/b^2)D .
	\end{gathered}
	\]
	Lemma~5.6.33(ii) and Proposition~5.6.48 of~\cite{zagreb} supply the moments for the map used in Theorem~A. The application to this map occurs in the proof of Theorem~5.9.1 there. The cost is measured by $|\mathcal T|\dim S^{\rm ram}$. Keeping this weight in the estimate is what lets us pay for denominators when the translates are assembled.

	Theorem~C (6.1.4 in~\cite{zagreb}) is the lower bound. Let $y_1,\ldots,y_n$ be any linearly independent target forms with $n\ge(1-4/b^2)D$. If this family has squared covolume bound $e^V$ and admits the index bound $\Delta$ just defined, then
	\[
	D(H-3\eta)\le V+2\Delta .
	\]
	The proof applies the product formula to ratios of Gram determinants of theta lifts. Clearing the denominators in a Gram determinant introduces a determinant factor for each of the two arguments of the inner product. This accounts for $2\Delta$. The norm calculation uses critical Hecke $L$-values. The regular families of twists in Theorem~7.3.1 of~\cite{zagreb} bound the denominators in this calculation. Section~\ref{select} uses quadratic twists to control zeros of Dirichlet $L$-functions.

	\subsection{The comparison}
	Choose $\mathcal T$ as in Theorem~B. The images of the short spanning set in Theorem~A span $\sum_{t\in\mathcal T}P_t(S^{\rm ram})$, so we can select a basis $y_1,\ldots,y_n$ from those images. Its size satisfies $(1-4/b^2)D\le n\le D$. For each $\sigma$, Hadamard's inequality bounds the Gram determinant by the product of the $n$ squared norms (Lemma~3.1.7 of~\cite{zagreb}). Hence we may take
	\[
	V=n(H-mr+\eta),\qquad \Delta=10D\log(1+2b^2)U.
	\]
	The value of $\Delta$ follows by substituting the upper bound for $|\mathcal T|\dim(S^{\rm ram})$ from Theorem~B into Theorem~A. Theorem~C now applies. Choosing a different basis for the second estimate would break the inference. Substitution and rearrangement give
	\[
	nmr\le (n-D)H+(n+3D)\eta+20D\log(1+2b^2)U.
	\]
	The rank defect contributes $(n-D)H\le0$, since $n\le D$ and $H\ge0$. Dropping it gives an upper bound. For large $x$ we have $n\ge D/2$ and $n+3D\le4D$, which gives the first inequality in \eqref{eq:cov}. The second holds for all sufficiently large $x$ because $\eta=LU$, $\log(1+2b^2)=O(L)$ and $L\to\infty$. This proves the comparison of Theorem~5.9.1 of~\cite{zagreb}. Dividing by $m$ gives the square-root saving in the prime remainder.

	\subsection{Extracting the square-root saving}
	Lemma~2.4.5 in~\cite{zagreb} relates the remainder $r$ of the arithmetic datum to the two prime remainders at $x_1$. Solving its identity for the term at $x$ gives \eqref{eq:rem}. By \eqref{eq:cov}, $f=\phi T_0$ and $T_0/S\le L$, the first term is at most $\phi L^6/m$. For all sufficiently large $x$, \eqref{eq:scales} gives $\log x_1\ge x^{\delta/12}$. Choose $B>24/\delta$ in \eqref{eq:pnt}. Both $R_{d,q}(x_1)$ and $R_{d,1}(x_1)$ are then $O_{d,q,\delta}(x^{-2})$. The coefficient $T_0/S$ is at most $L\le2x^\delta$. Using $m\ge\sqrt{x}$ in the first term yields
	\[
	\begin{gathered}
		R_{d,q}(x)\le 64\phi\,x^{-1/2+6\delta}
		+O_{d,q,\delta}\bigl((1+x^\delta)x^{-2}\bigr)
		\\(x\in\mathbb N,\ x\to\infty).
	\end{gathered}
	\]

	For a real $y\ge1$ put $x=\lfloor y\rfloor$. By \eqref{eq:pnt}, $R_{d,q}$ is locally absolutely continuous with derivative $E_{d,q}(u)/u^2$ almost everywhere. Since $E_{d,q}(u)=O_{d,q}(u)$ and $0\le y-x<1$, we have $|R_{d,q}(y)-R_{d,q}(x)|=O_{d,q}(1/x)$. Given $\eps>0$, choose $0<\delta<\min(1/100,\eps/7)$. As $x/y\to1$ and $6\delta<\eps$, the resulting upper bound is at most $y^{-1/2+\eps}$ for all sufficiently large real $y$. The threshold may depend on $d$ and $\eps$.

	\subsection{The compact formulation}
	The compact proof~\cite{compact} obtains the same ceiling for every positive multiple $M$ of $18480$ and every prime $d\equiv M/2-1\pmod M$. Here $R_{d,M}$ is defined by \eqref{stat} with $v=M$. For each $0<\theta<1/100$ the bound is
	\[
	R_{d,M}(x)\le x^{-1/2+8\theta}
	\qquad (x\ge X(M,d,\theta)).
	\]
	It holds for every real $x$ beyond the cutoff. The proof chooses its auxiliary scale so that the last two terms of \eqref{eq:rem}, taken together, are at most $x^{-10^6}$. The covolume comparison controls the first term. The bound is signed and limits $R_{d,M}$ from above only.

	In the written Definition~3.1.4 the clearing matrix at $\iota$ works under every allowed twist. In the compact definition \texttt{Data.IndexLe} the twist is fixed before existence of the matrix is asserted. The matrix may therefore depend on the twist. Both comparisons keep the family of forms fixed. Each uses the lower bound proved for its own index hypothesis~\cite{zagreb,compact}.

	Three modules in the compact source~\cite{compact} locate the comparison. In \texttt{New.\allowbreak Endgame.\allowbreak ShortAndEnough}, \texttt{short\_forms} and \texttt{enough\_forms} give the spanning and rank estimates. In \texttt{New.\allowbreak Endgame.\allowbreak LongForms}, the declaration \texttt{exists\_family\_\allowbreak covolumeSq\_le} selects the common family. The lower bound there is \texttt{integral\_forms\_long}. The module \texttt{New.Main} contains the comparison \texttt{star\_inequality} and the cutoff \texttt{eventually\_\allowbreak primeError\_\allowbreak le\_rpow}. The code bounds the cost of the missing dimensions even when the per-row upper height is negative. With $M=q$ and $\theta=\min(\eps/8,1/200)$ the cutoff implies the ceiling in Section~\ref{primes} for $x\ge\max(1,X(M,d,\theta))$. The final implication is named \texttt{entireL\_ne\_zero\_of\_\allowbreak primeError\_le} in the module \texttt{New.\allowbreak Endgame.\allowbreak OneSidedCriterion}.

	\section{Few quadratic twists have a zero in a fixed box}\label{sec:density}
	The choice of $d$ in Section~\ref{select} requires all the twisted $L$-functions to be free of zeros in the same box. There are only finitely many characters to consider. For each one we bound the number of primes that must be discarded.

	Fix a primitive Dirichlet character $\psi$ of conductor $M$ and a box $\beta\le\Rea s\le1$, $|\Ima s|\le H$, where $1/2<\beta<1$ and $H\ge0$. Call a prime $d\equiv7\pmod8$ with $d\nmid M$ exceptional if $L(s,\psi\lambda_d)$ has a zero in the box. The Euler product excludes zeros in $\Rea s>1$. We shall prove that
	\[
	\#\{d\le X:d\text{ is exceptional}\}
	\ll_{M,\beta,H} X^{1-(\beta-1/2)/18}.
	\]
	The proof follows \cite[Lemmas 2.1.13--2.1.16]{zagreb}.

	\subsection{Detecting a zero}
	For each such prime $d$, the character $\chi=\psi\lambda_d$ is primitive of conductor $Q=Md$ since $d\nmid M$. Its parity $j\in\{0,1\}$ is fixed by $(-1)^j=\chi(-1)=-\psi(-1)$. Put $w(y)=y^j e^{-\pi y^2}$. For any sequence with $|c(n)|\le1$ define
	\[
	\begin{gathered}
		\Theta(c,u)=\sqrt u\sum_{n\ge1}c(n)w(nu),\\
		J(c,T)=\int_{1/T}^{\infty}
		\bigl(|\Theta(c,u)|+|\Theta(\mu c,u)|\bigr)\frac{\dd u}{u},
	\end{gathered}
	\]
	where $(\mu c)(n)=\mu(n)c(n)$ and $\mu$ is the M\"obius function. We will show that a zero in the box forces $J(\chi,T)$ to be large. For $u>0$ the elementary bound $|w(nu)|\ll e^{-2nu}$ gives $|\Theta(c,u)|\ll u^{-1/2}e^{-u}$. For $c=\chi$ we also have
	\[
	\begin{gathered}
		\Theta(\chi,u)=\frac{\tau(\chi)}{i^j\sqrt Q}\,
		\Theta(\overline\chi,1/(Qu)),\\
		\tau(\chi)=\sum_{a\bmod Q}\chi(a)e^{2\pi ia/Q}.
	\end{gathered}
	\]
	Indeed $\chi(n)w(nu)$ is even in $n$, so summing over $\mathbb Z$ doubles the sum. Poisson summation in each residue class gives the identity since $\widehat w(y)=i^{-j}w(y)$ and $\sum_{a\bmod Q}\chi(a)e^{2\pi iak/Q}=\overline\chi(k)\tau(\chi)$. Primitivity gives $|\tau(\chi)|=\sqrt Q$. The weight $w$ is real, so $|\Theta(\overline\chi,u)|=|\Theta(\chi,u)|$.

	The Mellin transform of $w$ is $\Gamma_j(s)=\tfrac12\pi^{-(s+j)/2}\Gamma((s+j)/2)$. Termwise integration for $\Rea s>1$ gives
	\[
	\Gamma_j(s)L(s,\chi)
	=\int_0^\infty\Theta(\chi,u)u^{s-1/2}\frac{\dd u}{u}.
	\]
	For fixed $Q$ the theta identity gives exponential decay in $1/u$ at zero. Together with the decay at infinity this continues the integral to an entire function. Suppose $Q\le T^2$ and write $J=J(\chi,T)$. The substitution $u\mapsto1/(Qu)$ gives
	\[
	\int_0^\infty |\Theta(\chi,u)|\frac{\dd u}{u}
	=2\int_{1/\sqrt Q}^\infty |\Theta(\chi,u)|\frac{\dd u}{u}
	\le 2J .
	\]
	The M\"obius factor supplies an approximate reciprocal for $L(s,\chi)$. Set
	\[
	\begin{gathered}
		P(s)=\int_{1/T}^{\infty}\Theta(\mu\chi,u)u^{s-1/2}\frac{\dd u}{u},
		\\ D(s)=\Gamma_j(s)L(s,\chi)P(s)-\Gamma_j(s)^2.
	\end{gathered}
	\]
	On $1/2\le\Rea s\le2$ the portions of the two Mellin integrals below $u=1$ are bounded in modulus by $2J$ and $J$ respectively. The portions above $1$ are $O(1)$ by exponential decay. Thus $D$ is holomorphic and bounded on the strip. Put $\delta=(\beta-1/2)/9$ and suppose $J\le T^{2\delta}$. On $\Rea s=1/2$ we have $|D(s)|\ll T^{4\delta}$. On $\Rea s=2$ the absolutely convergent reciprocal Euler product gives $P(s)=\Gamma_j(s)/L(s,\chi)+O(T^{-1})$, since the integral omitted below $1/T$ is $O(\int_0^{1/T}\dd u)$. On this line $|\Gamma_j(s)L(s,\chi)|\ll1$, so $|D(s)|\ll T^{-1}$.

	By Hadamard's three-lines theorem,
	\[
	|D(s)|\ll T^{4\delta-(1+4\delta)\lambda},\qquad
	\lambda=\frac{\Rea s-1/2}{3/2}.
	\]
	For $\Rea s\ge\beta$ in the strip, $\lambda\ge6\delta$, so the exponent is at most $-2\delta-24\delta^2$. At a zero of $L(s,\chi)$ we have $D(s)=-\Gamma_j(s)^2$. The modulus of $\Gamma_j$ has a positive minimum on the fixed box. Hence, for all sufficiently large $T$, every exceptional prime with $Md\le T^2$ satisfies $J(\chi,T)>T^{2\delta}$.

	\subsection{Counting the exceptional primes}
	Write $n^\circ$ for the odd part of $n$. Quadratic reciprocity and $(2/d)=1$ give $(n/d)=(-d/n^\circ)$ when $d\equiv7\pmod8$, with both symbols zero if $d\mid n$. The Jacobi symbol on the right makes sense with any positive integer $v$ in place of $d$. For $|\alpha(n)|\le1$ put $c_v(n)=\alpha(n)(-v/n^\circ)$. Expanding $\sum_{1\le v\le T^2}|\Theta(c_v,u)|^2$ gives the inner sum
	\[
	\sum_{1\le v\le T^2}\left(\frac{-v}{h}\right),
	\qquad h=(nm)^\circ .
	\]
	When $h$ is a square the sum is at most $T^2$ in modulus. Such pairs have $n=2^a r\ell^2$ and $m=2^b rk^2$ with the same odd squarefree $r$. The sum of $(nm)^{-1/2-\delta}$ over these pairs converges. Indeed the sums over $a$ and $b$ are geometric and each of $r,\ell,k$ occurs with exponent $-1-2\delta$. Since $|w(y)|\ll_\delta y^{-1/2-\delta}$, the square terms contribute $O_\delta(T^2u^{-2\delta})$ to the second moment, including the factor $u$ from the two theta sums.

	When $h$ is nonsquare, $(\cdot/h)$ is a nonprincipal character with primitive conductor $f$. Let $B$ be the product of the primes dividing $h$ but not $f$. Inclusion--exclusion over those primes gives at most $2^{\omega(B)}$ sums of the primitive character, each $O(\sqrt f\log(2f))$ by P\'olya--Vinogradov. Since $2^{\omega(B)}\le2\sqrt B$ and $fB\mid h$, the inner sum is $O(\sqrt h\log(2h))$. Now $\sqrt h\log(2h)\ll_\delta(nm)^{1/2+\delta}$ and, for $0<u\le1$,
	\[
	\sum_{n\ge1}n^{1/2+\delta}|w(nu)|\ll_\delta u^{-3/2-\delta}.
	\]
	The nonsquare terms therefore contribute $O_\delta(u^{-2-2\delta})$. For $1/T\le u\le1$ this is $O_\delta(T^2u^{-2\delta})$. Cauchy--Schwarz now gives $\sum_{1\le v\le T^2}|\Theta(c_v,u)|\ll_\delta T^2u^{-\delta}$ on that interval. Applying this bound also to $\mu\alpha$ and using exponential decay for $u\ge1$ gives
	\[
	\sum_{1\le v\le T^2}J(c_v,T)\ll_\delta T^{2+\delta}.
	\]
	Take $\alpha=\psi$ and $T=\sqrt{MX}$. For every exceptional $d\le X$ we have $c_d=\psi\lambda_d$ and $Md\le T^2$. Each such $d$ contributes more than $T^{2\delta}$ once $X$ is sufficiently large. Their number is therefore $O_{M,\beta,H}(X^{1-\delta/2})$, as claimed.

	\section{What can be seen at fourth powers?}\label{sampling}

	Holtz samples the centered prime sum at the fourth powers. Her Theorem~1.1 uses the signed averages
	\begin{equation}
		\sum_{j\le T}4j^3R_{d,q}(j^4)\le C_{d,\eta}T^{2+\eta}\qquad(T\ge2).
		\label{eq:holtz}
	\end{equation}
	For each $\eta>0$ the set of primes $d\equiv9239\pmod q$ satisfying \eqref{eq:holtz} need only have $Z^{1-o(1)}$ members in $(Z,2Z]$ along an unbounded sequence of $Z$. Under these hypotheses Holtz proves RH \cite[Theorem~1.1]{holtz}. Both conventions determine the additive constant by $R_{d,q}(x)\to0$.

	\subsection{A pointwise special case}
	Suppose that, for every sufficiently small $\eps>0$, a set $D_\eps$ of positive upper relative density in the prime progression satisfies
	\[
	\begin{gathered}
		R_{d,q}(j^4)\le C_{d,\eps}j^{-2+4\eps}\\
		(d\in D_\eps,\ \ j\ \text{sufficiently large for }d,\eps).
	\end{gathered}
	\]
	\begin{figure}[t]
		\centering
		\includegraphics[width=\columnwidth]{chord-cost.pdf}
		\caption{\textbf{The cost of a gap.} Between consecutive mesh points the chord of $M_d$ lies above the curve. On the mesh $k^p$ the normalized midpoint gap (marks) tends to $p^2u^{-2/p}/(8\phi)$ (asymptotes). It reaches the square-root scale at $p=4$. No prime weight enters.}
		\label{fig:chord}
	\end{figure}

	Fix $\eta>0$ and take $0<\eps<\eta/4$. Multiplying by $4j^3$ and summing gives \eqref{eq:holtz}, since $\sum_{j\le T}j^{1+4\eps}=O(T^{2+4\eps})$. Finitely many initial terms change only the constant. The sum retains its signs.

	For arbitrarily large $Y$ the set $D_\eps$ has at least $cY/\log Y$ members up to $Y$ for some $c>0$. By the prime number theorem in the progression, the part up to $Y/2^K$ accounts for at most half that count once a sufficiently large $K$ has been fixed. One of the $K$ remaining dyadic intervals $(Z,2Z]$ therefore contains $\gg Z/\log Z$ members. This verifies Holtz's hypothesis with the same $D_\eps$. Holtz's theorem therefore gives RH under the pointwise hypothesis.

	\subsection{The cost of a gap}
	Li gives a second way to understand the fourth power. His equation~(3.3) bounds the cost of a single gap. His Proposition~7.5 applies it to adjacent fourth powers~\cite{li}. Write
	\[
	\begin{gathered}
		S_d(x)=\sum_n w_{d,q}(n)(x/n-1)_+,\\
		M_d(x)=x\log x/\phi+c_{d,q}x .
	\end{gathered}
	\]
	Here $S_d-M_d=xR_{d,q}(x)$. Each summand in $S_d$ is convex. On $[u,v]$ write $L_f$ for the chord of $f$. Since $S_d\le L_{S_d}$ and $M_d''(x)=1/(\phi x)$,
	\[
	0\le \frac{L_{M_d}(x)-M_d(x)}{x}
	\le \frac{(x-u)(v-x)}{2\phi ux}
	\le \frac{(v-u)^2}{8\phi u^2}.
	\]
	The middle inequality follows by comparison with the quadratic of constant second derivative $1/(\phi u)$ and the same endpoint values. With $u=k^4$ and $v=(k+1)^4$ the cost is $O(u^{-1/2})$. If the endpoint upper bounds hold, then $uR_{d,q}(u)\le C_{d,\eps}u^{1/2+\eps}$ and likewise at $v$. Interpolating these two upper bounds and dividing by $x$ gives a contribution at most $C'_{d,\eps}x^{-1/2+\eps}$, since $u\le x\le v$ and $v/u$ stays bounded. Adding the chord cost gives a pointwise upper bound for the signed remainder $R_{d,q}(x)$.

	There is a limit to what convexity alone can buy. At $x=(u+v)/2$ the same comparison with $M_d''\ge 1/(\phi v)$ gives $L_{M_d}(x)-M_d(x)\ge(v-u)^2/(8\phi v)$. The polygon joining the sampled values of $M_d$ is itself convex. On a mesh $u=k^p$, $v=(k+1)^p$ with fixed $p>0$, its normalized midpoint error has order $u^{-2/p}$ despite exact agreement at every endpoint. Thus $p=4$ is the coarsest power mesh that gives a square-root-scale interpolation penalty by convexity alone (Fig.~\ref{fig:chord}).

	\bibliographystyle{apsrev4-2}
	\bibliography{quartet}
\end{document}